\documentclass[12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[letterpaper,textwidth=16cm,textheight=23cm,centering]{geometry}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Carmichael numbers in short intervals},pdfauthor={},
  pdfsubject={Products of distinct primes in short intervals and arithmetic progressions}}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}{Proposition}[section]
\numberwithin{equation}{section}
\newcommand{\ep}{\varepsilon}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\R}{\mathbb R}
\newcommand{\one}{\mathbf 1}
\newcommand{\cE}{\mathcal E}
\newcommand{\cS}{\mathcal S}
\newcommand{\cZ}{\mathcal Z}
\DeclareMathOperator{\Var}{Var}
\DeclareMathOperator{\lcm}{lcm}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{\texttt{arXiv:#1}}}
\newcommand{\preprint}[2]{\href{https://raw.githubusercontent.com/openai/math/main/preprints/#1/paper.pdf}{\emph{#2}}}
\title{Carmichael numbers in short intervals}
\date{}
\author{Haozhe Gou}
\address{School of Mathematics, Shandong University, Jinan 250100, China}
\email{haozhegou@gmail.com}
\begin{document}
\baselineskip=16pt
\begin{abstract}
Fix~$0<\ep<1/2$ and an arithmetic progression containing a Carmichael number~$N_0$. We show that for all sufficiently large~$x$ the progression contains~$x^{1/2+\ep-o(1)}$ Carmichael numbers~$n$ in~$(x,x+x^{1/2+\ep}]$. Our proof follows the strategy of Granville \cite{G} and uses the 7/8 zero-free region for Dirichlet~$L$-functions and a bound for primes with smooth predecessors, both from preprints by OpenAI.
\end{abstract}
\maketitle
\setcounter{tocdepth}{1}
%\tableofcontents

\section{Introduction}

Fermat's little theorem states that if~$n$ is prime, then~$a^n\equiv a\pmod n$ for every integer~$a$. A composite integer with this property is called a \emph{Carmichael number}. In 1885 \v{S}imerka~\cite[p.~224]{Simerka} listed the seven examples
\begin{equation*}
 561,\quad 1105,\quad 1729,\quad 2465,\quad 2821,\quad 6601,\quad 8911\,.
\end{equation*}
Korselt~\cite{K} showed in 1899 that a composite integer~$n$ is a Carmichael number if and only if it is squarefree and
\begin{equation*}
 p-1\mid n-1\qquad\text{for every prime }p\mid n\,.
\end{equation*}
For instance,~$561=3\cdot11\cdot17$ and each of~$2,10,16$ divides~$560$. Carmichael discussed this example in 1910~\cite{C10} and gave a method for constructing others in 1912~\cite{C12}.

All seven examples have three prime factors. In 1939 Chernick~\cite{Ch} gave a construction based on the identity
\begin{equation*}
 (6m+1)(12m+1)(18m+1)=1+36m(1+11m+36m^2)\,.
\end{equation*}
Since~$6m,12m,18m$ all divide~$36m$, the product is a Carmichael number whenever the three factors are prime. Taking~$m=1$ gives~$1729$. Infinitude in this family would require the three factors to be prime simultaneously for infinitely many~$m$.

\subsection{The counting function}
Let~$C(x)$ count the Carmichael numbers up to~$x$. In 1956 Erd\H os~\cite[pp.~201, 206]{E} proposed allowing the number of prime factors to grow. Take a positive integer~$L$ for which many primes~$p$ satisfy~$p-1\mid L$. By Korselt's criterion, any product of two or more distinct such primes that is congruent to~$1$ modulo~$L$ is a Carmichael number. On this basis Erd\H os conjectured that~$C(x)=x^{1-o(1)}$.

Pomerance~\cite[\S4, (13)]{P} proved in 1981 that
\begin{equation*}
 \log\frac{x}{C(x)}\ge(1+o(1))\frac{\log x\,\log\log\log x}{\log\log x}
\end{equation*}
and conjectured that the two sides are asymptotic. In 1994 Alford, Granville and Pomerance~\cite[p.~705]{AGP} proved that~$C(x)>x^{2/7}$ for all large~$x$, establishing infinitude. Harman~\cite{Ha} raised the exponent above~$1/3$, and Lichtman~\cite[Corollary~1.2]{Li} raised it to~$0.3389$. In 2026 Kohlmeyer, Kruer, Howe and Huffman~\cite{KKHH} gave a proof of Erd\H os's conjecture, followed by a second proof by Granville~\cite[Theorem~1.1]{G}.

\subsection{Short intervals and arithmetic progressions}
The estimate~$C(x)=x^{1-o(1)}$ alone does not imply that~$C(2x)>C(x)$ for all large~$x$. Alford, Granville and Pomerance~\cite[p.~708]{AGP} asked whether there is a Carmichael number between~$x$ and~$2x$ for every sufficiently large~$x$, and whether some fixed prime divides infinitely many Carmichael numbers.

Larsen~\cite[Theorem~1]{La} answered the first question by proving that for every fixed~$\eta>0$ and all sufficiently large~$x$,
\begin{equation*}
 C\left(x+\frac{x}{(\log x)^{1/(2+\eta)}}\right)-C(x)
 \ge \exp\left(\frac{\log x}{(\log\log x)^{2+\eta}}\right)\,.
\end{equation*}
Very recently, Mele~\cite[Theorem~1.1]{Me} proved that
$C(x+x^{1-(1/2-\eta)/\log\log x})-C(x)\ge x^{1/2-\eta}$
for every fixed~$0<\eta<1/2$ and all sufficiently large~$x$ under the GRH for Dirichlet~$L$-functions.

The second question asks about the residue class~$0$ modulo a prime. Earlier work on arithmetic progressions dealt with reduced classes. In 2013 Matom\"aki~\cite[Theorem~1]{Mat} proved that if~$(a,M)=1$ and~$a$ is a square modulo~$M$, then at least~$x^{1/5}$ Carmichael numbers up to~$x$ lie in the class~$a\bmod M$ for all sufficiently large~$x$. That same year Wright~\cite{Wr} proved infinitude in every reduced class.

Larsen~\cite[Theorem~1 and \S9]{LaAP} showed that any fixed residue class containing one Carmichael number contains at least~$x^{1/168-\eta}$ of them up to~$x$ for all large~$x$. The class~$0\bmod 3$ contains~$561$, so in particular infinitely many Carmichael numbers are divisible by~$3$.

\subsection{The main result}
Both analytic inputs below follow from preprints by OpenAI. We give the deduction of~$(\cS)$ in~\S\ref{sub:inputs}.

\noindent\textup{($\cZ$)}\quad\emph{Zero-free half-plane}~\cite[Theorem~1.1, p.~4]{Z}.
Every Dirichlet~$L$-function, including~$\zeta(s)$, is zero-free in~$\Re s>7/8$.

\noindent\textup{($\cS$)}\quad\emph{Primes with smooth predecessors}~\cite[\S7, proof of Theorem~1.2]{W}.
For fixed~$0<\alpha<1/4$ and all large~$z$, at least~$z^{1-o(1)}$ primes~$2z<p\le4z+1$ satisfy
\begin{equation*}
 (\log z)^{20}\le\ell\le z^\alpha\qquad\text{for every prime }\ell\mid(p-1)/2\,.
\end{equation*}

\begin{theorem}\label{thm:main}
Assume~$\cZ$ and~$\cS$. Fix~$0<\ep<1/2$ and a positive integer~$M$. Let~$N_0$ be~$1$ or a fixed Carmichael number. For every sufficiently large real~$x$ there are at least~$x^{1/2+\ep-o(1)}$ Carmichael numbers~$n$ satisfying
\begin{equation}\label{eq:goal}
 x<n\le x+x^{1/2+\ep},\qquad N_0\mid n,\qquad n/N_0\equiv1\pmod M\,.
\end{equation}
For each fixed~$D>1000/\ep$, at least~$x^{1/2+\ep-1/D-o(1)}$ such~$n$ have~$n/N_0$ equal to a product of exactly
\begin{equation}\label{eq:h}
 h=2\left\lfloor\frac{\log(x/N_0)}{2D\log\log x}\right\rfloor
\end{equation}
distinct primes, each of size~$\asymp(\log x)^D$.
\end{theorem}

Choosing a Carmichael number~$N_0$ in the given class yields~$n\equiv N_0\pmod{MN_0}$, even if~$(N_0,M)>1$. The first exponent is sharp by the length of the interval. Proposition~\ref{prop:upper} gives a matching upper bound for the second exponent. Under the Riemann hypothesis, Younis~\cite[Theorem~1.3]{Y} obtains an asymptotic in these intervals for integers with all prime factors at most~$(\log x)^D$ for sufficiently large~$D=D(\ep)$.

\subsection{Outline of the proof}
Korselt's criterion reduces the construction to finding products of~$h$ primes in a prescribed residue class. Following Larsen~\cite[\S4, proof of Theorem~4]{La}, we use Dirichlet characters to detect the class and Fourier inversion to locate the logarithm of the product.

Choosing one prime independently from each of~$h$ disjoint sets ensures that the primes are distinct. In all but~$o(\sqrt h)$ sets we take equal numbers of primes on either side of~$Y=(x/N_0)^{1/h}$. Weighting~$p$ by~$1/|\log(p/Y)|$ gives~$\log(p/Y)$ mean zero.

The interval requires frequencies of order~$x^{1/2-\ep}$. We apply mean square estimates to two blocks of primes, each with product of size~$x^{1/2-\ep/4+o(1)}$. The remaining factors give a power saving outside a set of small measure. Adapting an idea of Granville~\cite[\S2, (2.2)--(2.6)]{G}, we use pairs of auxiliary primes to control the exceptional frequencies away from the main terms. Choosing one prime from each pair keeps the number of factors fixed.

\subsection*{Acknowledgements}
The author thanks Andrew Granville for his inspiring talks on
Carmichael numbers in Sanya and at Tsinghua University, and for his helpful conversations about this problem.
The author also thanks Max Wenqiang Xu for valuable discussions. 

\subsection*{Use of AI}
The author suggested using OpenAI's result on primes with smooth predecessors~\cite{W} to count Carmichael numbers in short intervals. The AI model Astra~6.3 carried out all the calculations in the first version. The author then used AI to help improve the results and simplify the proof following Granville's approach~\cite{G}, to check references, and to draft and revise the manuscript. The author has checked and understands all the results in this paper and takes full responsibility for them.

\section{Two estimates for products of primes}\label{sec:est}

Fix~$D>1000/\ep$, take~$h$ as in~\eqref{eq:h} and write
\begin{equation}\label{eq:scale}
 Y=(x/N_0)^{1/h}\sim(\log x)^D,\qquad T=x^{1/2-\ep/2}\,.
\end{equation}
Indeed,~$\log Y=D\log\log x+O_D((\log\log x)^2/\log x)$, so~$h=Y^{1/D+o(1)}$. Implied constants may depend on the fixed parameters.

\subsection{A twisted sum over primes}
Assume~$\cZ$. For fixed~$W\in C_c^\infty(0,\infty)$, a character~$\xi$ modulo~$d\le x^2$ and~$|t|\le 2T$, we have
\begin{equation}\label{eq:prime}
 \sum_p W(p/Y)\log p\,\xi(p)(p/Y)^{it}
 =\one_{\xi\ \mathrm{principal}}Y\int_0^\infty W(u)u^{it}\,du+O_W(Y^{15/16})\,.
\end{equation}
Replacing~$\xi$ by the inducing primitive character changes the sum by~$O_W(\log(2d))$. Higher prime powers with von Mangoldt weights contribute~$O_W(\sqrt Y\log^2Y)$. For the primitive character, Mellin inversion gives the integral
\begin{equation*}
 -\frac{1}{2\pi i}\int_{\Re s=2}\frac{L'}{L}(s,\xi)Y^s\widetilde W(s+it)\,ds\,,
 \qquad \widetilde W(s)=\int_0^\infty W(u)u^{s-1}\,du\,.
\end{equation*}
Shift to~$\Re s=9/10$. Only~$\zeta$ contributes a residue. Indeed, on any disc of centre~$2+iv$ and fixed radius less than~$9/8$, hypothesis~$\cZ$ gives an analytic logarithm of~$L(s,\xi)$, with~$(s-1)\zeta(s)/(s+1)$ used in the principal case. Choose it bounded at the centre by the Euler product. Its real part is at most~$C\log(2d(2+|v|))$ by partial summation, using~$|\sum_{n\le u}\xi(n)|\le d$ for nonprincipal~$\xi$ and~$\lfloor u\rfloor=u+O(1)$ for~$\zeta$. Borel--Carath\'eodory and Cauchy's estimate on successively smaller discs give the same order of bound for its derivative up to radius~$11/10<9/8$. On the new line this bounds~$L'/L$ as well. Since~$\widetilde W(\sigma+i(v+t))\ll_W(1+|v+t|)^{-3}$ throughout the strip, the integral is~$O_W(Y^{9/10}\log x)=O_W(Y^{15/16})$ by~\eqref{eq:scale}.

\subsection{Large and small values}
Fix~$0<c_1<c_2$. Choose primes~$p_1,\ldots,p_m$ independently from disjoint sets in~$[c_1Y,c_2Y]$, with~$m\sim h$. Suppose that each individual prime has probability at most~$Y^{-1+1/D+o(1)}$, uniformly in the sets. Put
\begin{equation*}
 F_\nu(\chi,t)=\E\big(\chi(p_\nu)(p_\nu/Y)^{it}\big)\,.
\end{equation*}
The modulus will depend on the primes chosen in Section~\ref{sec:proof}. We therefore consider all primitive characters~$\chi$ of conductor at most~$x$ and all~$|t|\le T$, with counting measure in~$\chi$ and Lebesgue measure in~$t$.

\begin{lemma}\label{lem:bounds}
Assume~$\cZ$. The set
\begin{equation*}
 \cE=\{(\chi,t):\max_{\nu\le m}|F_\nu(\chi,t)|\ge Y^{-1/64}\}
\end{equation*}
has measure at most~$Y$. For each~$\chi$ we have
\begin{equation}\label{eq:small}
 \int_{\substack{|t|\le T\\(\chi,t)\notin\cE}}
 \prod_{\nu=1}^m |F_\nu(\chi,t)|\,dt\ll x^{-\ep/200}\,.
\end{equation}
\end{lemma}

\begin{proof}
Fix~$\nu$ and let~$E$ be the set where~$|F_\nu|\ge Y^{-1/64}$. Choose~$|c(\chi,t)|=1$ so that~$cF_\nu=|F_\nu|$ on~$E$. Take~$W\ge0$ in~\eqref{eq:prime} equal to one on~$[c_1,c_2]$. Cauchy--Schwarz gives
\begin{align*}
 Y^{-1/32}|E|^2
 &\le \bigg(\sum_p\frac{\Prob(p_\nu=p)^2}{\log p}\bigg)
 \sum_p W(p/Y)\log p\,
 \bigg|\int_E c(\chi,t)\chi(p)(p/Y)^{it}\,d(\chi,t)\bigg|^2\\
 &\ll Y^{-1+1/D+o(1)}\big(Y|E|+Y^{15/16}|E|^2\big)\,.
\end{align*}
When we expand the square, primitivity ensures that~$\chi\overline{\chi'}$ is principal only if~$\chi=\chi'$. The modulus is at most~$x^2$ and~$|t-t'|\le2T$. For equal characters two integrations by parts bound the main term in~\eqref{eq:prime} by~$O_W(Y/(1+(t-t')^2))$, with integral~$O_W(Y)$ in~$t'$. Since~$1/D<1/32$, we can absorb the quadratic term. Thus~$|E|\ll Y^{1/32+1/D+o(1)}$. Summing over~$\nu$ proves the first assertion.

For the second, take two disjoint blocks of~$r=\lfloor(1/2-\ep/4)h\rfloor$ indices each. For either block~$I$, the product of the~$F_\nu$ is, up to a factor of modulus one, a sum~$\sum_{n\le K}a_n n^{it}$ with
\begin{equation*}
 K=(c_2Y)^r=x^{1/2-\ep/4+o(1)}>T,\qquad
 \sum_{n\le K}|a_n|^2\le Y^{-r(1-1/D+o(1))}\,.
\end{equation*}
Indeed, the sets are disjoint, so each product occurs once. Thus~$\sum_n|a_n|\le1$ and each~$|a_n|$ is at most the product of the maximal probabilities in the~$r$ sets. Hence
\begin{equation}\label{eq:mean}
 \int_{-T}^T\prod_{\nu\in I}|F_\nu(\chi,t)|^2\,dt
 \ll (T+K\log K)\sum_n|a_n|^2\le x^{1/(2D)+o(1)}\,.
\end{equation}
For~\eqref{eq:mean}, expand the square. When~$n\ne l$, use~$|\log(n/l)|^{-1}\le K/|n-l|$ and~$2|a_na_l|\le |a_n|^2+|a_l|^2$, then sum the harmonic series. Off~$\cE$, the other~$m-2r$ factors are each smaller than~$Y^{-1/64}$. Cauchy--Schwarz on the two blocks gives the bound
\begin{equation*}
 Y^{-(m-2r)/64} x^{1/(2D)+o(1)}
 = x^{-\ep/128+1/(2D)+o(1)}\ll x^{-\ep/200}\,.
\end{equation*}
Here we used~$m-2r\sim\ep h/2$ and~$D>1000/\ep$.
\end{proof}

\subsection{Sources of the analytic inputs}\label{sub:inputs}
The Dirichlet case of~\cite[Theorem~1.1]{Z} gives~$(\cZ)$ directly. OpenAI also provides a \href{https://github.com/openai/math/blob/main/lean/docs/003.md}{Lean formalization} covering all Dirichlet characters, with the pole at~$s=1$ for principal characters excluded.

For~$(\cS)$, OpenAI~\cite[Theorem~1.2]{W} gives a count of primes~$2z<p\le5z$ for which every prime factor of~$p-1$ is at most~$z^\alpha$. The proof gives both the shorter range and the lower cutoff we need. Take~$x=z$ and~$\delta=\alpha$ in~\cite[\S7.1, pp.~53--54]{W}. By~\cite[Proposition~7.1, p.~54]{W}, the nonnegative weights~$w(u)=A(u)\Psi(u/z)$ are supported on integers~$z\le u\le2z$ all of whose prime factors lie in~$[(\log z)^{20},z^\alpha]$. By~\cite[(7.2), (7.3) and the end of \S7.7, p.~65]{W},
\begin{equation*}
 \sum_{2u+1\ \mathrm{prime}}w(u)\gg\frac{1}{\log z}\sum_u w(u)
 \gg\frac{z}{(\log z)^C}\,,\qquad \max_u w(u)\le\exp(O(\sqrt{\log z}))\,.
\end{equation*}
Since~$u\mapsto 2u+1$ is injective, the number of distinct primes~$p=2u+1$ with~$w(u)>0$ is at least
\begin{equation*}
 \frac{\sum_{2u+1\ \mathrm{prime}}w(u)}{\max_u w(u)}
 \gg \frac{z}{(\log z)^C}\exp(-O(\sqrt{\log z}))=z^{1-o(1)}\,.
\end{equation*}
On the support of~$w$ we have~$2z<p\le4z+1$ and~$(p-1)/2=u$, which proves~$(\cS)$.

\section{Proof of the theorem}\label{sec:proof}

\subsection{Choosing the prime factors}
We choose one prime from each of~$h$ disjoint sets, reserving~$j=\lceil(\log Y)^2\rceil=o(\sqrt h)$ pairs for the large values in Lemma~\ref{lem:bounds}.

Apply~$\cS$ with~$\alpha=1/(2D)$ at~$z=Y/10$ and~$z=Y$. This gives~$Y^{1-o(1)}$ primes in each of~$(Y/5,Y/2]$ and~$(2Y,5Y]$. We can therefore give each of the first~$m=h-j$ sets the same number~$s=Y^{1-1/D+o(1)}$ of primes from each interval. In the~$\nu$th set choose~$p_\nu$ with
\begin{equation}\label{eq:weight}
 \Prob(p_\nu=p)\ \propto\ \frac{1}{|\log(p/Y)|}\,,
 \qquad\text{so that}\qquad \E\log(p_\nu/Y)=0\,.
\end{equation}
The numerator of the mean has~$s$ terms of each sign, all of modulus one. As~$\log 2\le|\log(p/Y)|\le\log 5$, each probability is~$O(1/s)$ and~$\Var\log(p_\nu/Y)\asymp1$. Take these choices independently and form~$\cE$ by Lemma~\ref{lem:bounds} with~$c_1=1/5$ and~$c_2=5$.

Put~$B=12MN_0\lcm_{p\mid N_0}(p-1)$, taking the empty least common multiple to be one. Every candidate in the first~$m$ sets satisfies
\begin{equation}\label{eq:q}
 p\equiv-1\pmod{12},\qquad \gcd((p-1)/2,B)=1\,.
\end{equation}
Indeed~$\cS$ gives the coprimality, so~$p\equiv3\pmod4$ and~$p\not\equiv0,1\pmod3$.

\subsection{The auxiliary pairs}
We seek~$j$ pairs of primes~$(q_k,q_k')$ in~$(Y/10,Y/6)$ satisfying~\eqref{eq:q}. Choosing one prime from each pair uniformly and independently gives the factor
\begin{equation*}
 Q(\chi,t)=\prod_{k=1}^j\frac{\chi(q_k)(q_k/Y)^{it}+\chi(q_k')(q_k'/Y)^{it}}{2}\,.
\end{equation*}
The main terms come from the frequencies
\begin{equation*}
 \mathcal M=\{(\chi,t):\mathrm{cond}(\chi)\mid12,\ |t|\le 1/10\}\,.
\end{equation*}
We can choose the~$2j$ primes to be distinct and to satisfy
\begin{equation}\label{eq:exceptional}
 \int_{\cE\setminus\mathcal M}|Q(\chi,t)|\,d(\chi,t)=o(h^{-1/2})\,.
\end{equation}

Take a smooth~$W\ge0$ of integral one with compact support in~$(1/10,1/6)$. Draw~$2j$ primes independently from those satisfying~\eqref{eq:q}, with weights~$W(q/Y)\log q$. For a single draw let~$Z=\chi(q)(q/Y)^{it}$. Expanding the indicator of~\eqref{eq:q} in characters modulo~$B$ and applying~\eqref{eq:prime} gives
\begin{equation}\label{eq:contraction}
 \E Z=\kappa(\chi)\int W(u)u^{it}\,du+O_B(Y^{-1/16})\,.
\end{equation}
The total weight is~$\asymp_B Y$. The twists have modulus at most~$Bx\le x^2$. If the conductor divides~$B$,~$\kappa(\chi)$ is the average of~$\chi$ over the allowed unit classes. Otherwise no twist is principal and~$\kappa(\chi)=0$.

We prescribe~$-1$ modulo~$12$ and exclude~$0,1$ modulo primes~$\ell\ge5$ dividing~$B$. Averaging over all lifts gives zero unless~$\chi$ factors through these moduli. A nonprincipal component~$\psi$ modulo such an~$\ell$ contributes
\begin{equation*}
 \frac{1}{\ell-2}\sum_{b=2}^{\ell-1}\psi(b)=-\frac{1}{\ell-2}\,.
\end{equation*}
Thus~$|\kappa(\chi)|\le1/3$ unless the conductor divides~$12$. For~$t\ne0$ the integral in~\eqref{eq:contraction} has modulus strictly less than one since~$u^{it}$ varies on the support of~$W$. By continuity and decay, the bound is uniform for~$|t|\ge1/10$.

Hence outside~$\mathcal M$, for an independent copy~$Z'$ and a fixed~$c>0$,
\begin{equation*}
 \E\left|\frac{Z+Z'}2\right|^2
 \le\frac{1+|\E Z|^2}{2}\le 1-c\,.
\end{equation*}
Independence and Lemma~\ref{lem:bounds} bound the expected integral in~\eqref{eq:exceptional} by~$Y(1-c)^{j/2}=o(h^{-1/2})$. As the probability of repetition is~$O_B(j^2\log Y/Y)=o(1)$, we can fix disjoint pairs satisfying~\eqref{eq:exceptional}.

\subsection{The congruence condition}
Choose one prime uniformly from each fixed pair, making all~$h$ choices independent. Denote their product by~$P$. Taking the least common multiple over all candidate primes, including both members of each pair, put
\begin{equation*}
 L=\lcm_p\frac{p-1}{2}\,,\qquad A=BL\,.
\end{equation*}
By~\eqref{eq:q},~$(B,L)=1$. The first~$m$ sets contribute only prime powers of size at most~$5Y$ with base at most~$Y^{1/(2D)}$. Hence
\begin{equation*}
 \log A\le\log B+\big(\pi(Y^{1/(2D)})+2j\big)\log(5Y)
 \ll_D \sqrt{\log x}\,.
\end{equation*}
All prime divisors of~$A$ are smaller than~$Y/10$, since~$B$ is fixed and~$(q-1)/2<Y/12$ for the auxiliary primes. Thus every candidate is a unit modulo~$A$.

As~$N_0\mid B$ and~$(B,L)=1$, there is a unique reduced class~$a\bmod A$ with
\begin{equation}\label{eq:target}
 a\equiv1\pmod B,\qquad N_0a\equiv1\pmod L\,.
\end{equation}
If~$P\equiv a\pmod A$, then~$N_0P$ is squarefree and~$P\equiv1\pmod M$. Since~$N_0P$ and~$L$ are odd,~\eqref{eq:target} gives
\begin{equation*}
 p-1\mid 2L\mid N_0P-1\qquad(p\mid P)\,.
\end{equation*}
For~$p\mid N_0$ the divisibility~$p-1\mid N_0P-1$ follows from~$p-1\mid N_0-1$ and~$P\equiv1\pmod B$. Korselt's criterion therefore gives a Carmichael number.

\subsection{Locating the product}
Put
\begin{equation*}
 S=\log(N_0P/x)=\sum_{p\mid P}\log(p/Y),\qquad
 \Delta=\log(1+x^{-1/2+\ep})\,.
\end{equation*}
Thus the required interval is exactly~$0<S\le\Delta$. Take~$0\le g\le1$ smooth, supported in~$(0,1)$ and of positive integral, and put~$\widehat g(t)=\int_\R g(u)e^{-itu}\,du$. Orthogonality and Fourier inversion give
\begin{align}
 &\E\big(\one_{P\equiv a\bmod A}\,g(S/\Delta)\big)\notag\\
 &\quad=\frac{\Delta}{2\pi\varphi(A)}
 \sum_{\chi\bmod A}\overline{\chi(a)}
 \int_{-T}^T\widehat g(\Delta t)\,Q(\chi,t)\prod_{\nu=1}^m F_\nu(\chi,t)\,dt
 +O(x^{-2})\,.\label{eq:fourier}
\end{align}
Indeed, the omitted tail is~$\ll_b(\Delta T)^{-b}$ for any fixed~$b>0$, and~$\Delta T\sim x^{\ep/2}$. We identify each character with its primitive inducing character, since all candidates are units and~$A=x^{o(1)}\le x$.

Before multiplication by~$\Delta/(2\pi\varphi(A))$, the contribution outside~$\mathcal M$ is~$o(h^{-1/2})$. This follows from~\eqref{eq:exceptional} on~$\cE$ and from~\eqref{eq:small} summed over~$\varphi(A)=x^{o(1)}$ characters elsewhere.

\subsection{The four main terms}
Precisely four characters modulo~$A$ are induced by the characters modulo~$12$. Since~$P\equiv(-1)^h\equiv a\equiv1\pmod{12}$, each satisfies
\begin{equation*}
 \overline{\chi(a)}\,Q(\chi,t)\prod_{\nu=1}^m F_\nu(\chi,t)
 =\E\big(\chi(P)\overline{\chi(a)}e^{itS}\big)=\E e^{itS}\,.
\end{equation*}

Write~$V=\Var S$. The choice~\eqref{eq:weight} and the~$j$ bounded auxiliary terms give
\begin{equation*}
 \E S=O(j)=o(\sqrt h),\qquad V\asymp h\,.
\end{equation*}
For fixed~$u$, Taylor expansion for the independent bounded summands gives
\begin{equation*}
 \E e^{iuS/\sqrt V}
 =\exp\left(\frac{iu\E S}{\sqrt V}-\frac{u^2}{2}+O_u(hV^{-3/2})\right)
 \longrightarrow e^{-u^2/2}\,.
\end{equation*}
If~$X$ is any summand and~$X'$ an independent copy, then for~$|t|\le1/10$,
\begin{equation*}
 1-|\E e^{itX}|^2=\E(1-\cos(t(X-X')))\gg t^2\Var X
\end{equation*}
since~$|X|\le\log 10$. Multiplying gives~$|\E e^{itS}|\le e^{-cVt^2}$ for some~$c>0$. Substituting~$t=u/\sqrt V$ in~\eqref{eq:fourier} and applying dominated convergence, we obtain
\begin{equation*}
 \E\big(\one_{P\equiv a\bmod A}\,g(S/\Delta)\big)
 =(4\widehat g(0)+o(1))\frac{\Delta}{\varphi(A)\sqrt{2\pi V}}\,.
\end{equation*}
By unique factorisation, each product determines all the choices. Its probability is at most
\begin{equation*}
 2^{-j}(C/s)^m=Y^{-h(1-1/D+o(1))}=x^{-1+1/D+o(1)}
\end{equation*}
for some fixed~$C$. Since~$0\le g(S/\Delta)\le\one_{0<S\le\Delta}$, division gives at least
\begin{equation*}
 x^{1-1/D+o(1)}\frac{\Delta}{\varphi(A)\sqrt h}
 =x^{1/2+\ep-1/D+o(1)}
\end{equation*}
distinct integers. For the count in~\eqref{eq:goal} without restrictions on the factors of~$n/N_0$, the lower limit of its logarithm divided by~$\log x$ is therefore at least~$1/2+\ep-1/D$ for each fixed~$D>1000/\ep$. Letting~$D$ tend to infinity proves Theorem~\ref{thm:main}.\qed

\subsection{A matching upper bound}\label{sec:upper}
\begin{proposition}\label{prop:upper}
Assume~$\cZ$ and fix~$0<c_1<c_2$. There are at most~$x^{1/2+\ep-1/D+o(1)}$ products~$P$ of~$h$ distinct primes in~$[c_1Y,c_2Y]$ satisfying~$x<N_0P\le x+x^{1/2+\ep}$.
\end{proposition}

\begin{proof}
Permute the primes in this range uniformly at random and divide the list into~$h$ sets of sizes differing by at most one. Draw one prime independently and uniformly from each set. Each set has size~$Y^{1-1/D+o(1)}$ by the prime number theorem, so Lemma~\ref{lem:bounds} applies uniformly with~$m=h$. Use~\eqref{eq:fourier} with~$A=1$,~$Q=1$ and a smooth nonnegative majorant of~$\one_{[0,1]}$ of compact support. Bounding the integrand trivially on~$\cE$ and using~\eqref{eq:small} elsewhere gives
\begin{equation*}
 \Prob(0<S\le\Delta)\ll\Delta(Y+x^{-\ep/200})+x^{-2}\,.
\end{equation*}
By symmetry the sample, averaged over the permutation, is uniform on all~$h$-element subsets. There are at most~$(ec_2Y/h)^h=x^{1-1/D+o(1)}$ of them, proving the bound.
\end{proof}

\end{document}